\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.15in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The uniform hyperplane problem for Banach spaces},
            pdfauthor={Samir Hamad}}
\allowdisplaybreaks[2]

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\E}{\mathcal E}
\newcommand{\field}{\mathbb F_2}
\newcommand{\ulim}{\lim_{\U}}
\newcommand{\pair}{\mathcal P}
\newcommand{\Ball}{\mathbb B}
\newcommand{\test}{\mathcal T}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\codim}{codim}
\DeclareRobustCommand{\AuthorEmail}

\title[The uniform hyperplane problem]{The uniform hyperplane problem for Banach spaces}
\author[Samir Hamad]{Samir Hamad\\\AuthorEmail}
\date{15 December 2026}


\email{hamad@math.uni-kiel.de}
\begin{document}
\begin{abstract}
We prove that the real Kalton--Peck space $Z_p$, $2<p<\infty$, is not
uniformly homeomorphic to any of its closed hyperplanes. More generally,
two closed subspaces of finite codimension in $Z_p$ are uniformly
homeomorphic if and only if their codimensions have the same parity.
\end{abstract}
\maketitle

\section{Introduction}

The uniform hyperplane problem asks whether every infinite-dimensional
Banach space is uniformly homeomorphic to one of its closed hyperplanes.
A uniform homeomorphism is a bijection such that both the map and its
inverse are uniformly continuous. All Banach spaces in this paper are real.

Gowers \cite{G} constructed a space with an unconditional basis
which is not isomorphic to any proper closed subspace. Gowers and
Maurey \cite{GM} proved that every hereditarily indecomposable
Banach space has this property. They later constructed a space
isomorphic to its closed subspaces of finite codimension precisely
when the codimension is even \cite{GM2}.

Ribe's example of two uniformly homeomorphic, nonisomorphic
separable Banach spaces \cite{R} shows why a linear obstruction
alone does not settle the uniform problem. For $1<p<\infty$,
Johnson, Lindenstrauss and Schechtman \cite{JLS} proved that
every Banach space uniformly homeomorphic to $\ell_p$ is
linearly isomorphic to $\ell_p$.

Kalton and Peck \cite{KP} constructed nontrivial twisted sums $Z_p$
of $\ell_p$ with itself. Das, Ferenczi and Rosendal \cite{DFR}
proved that no hyperplane of $Z_2$ admits a complex structure.
In particular, $Z_2$ is not linearly isomorphic to a hyperplane.
They noted that the linear hyperplane problem remained open for
$Z_p$ when $p\ne2$ \cite[p.~11]{DFR}.

\begin{theorem}\label{main}
Let $2<p<\infty$. The space $Z_p$ is not uniformly homeomorphic to
any of its closed hyperplanes.
\end{theorem}

Thus $Z_4$ gives a negative answer to the uniform hyperplane problem.
Corollary~\ref{parity} classifies the closed finite-codimensional
subspaces of $Z_p$ up to uniform homeomorphism for $p>2$.
By duality we also obtain the linear conclusion for $1<p<2$
(Corollary~\ref{linear}).

Let $J$ be the composition of the quotient $Z_p\to\ell_p$ with
the inclusion $\ell_p\to Z_p$. Then $J^2=0$. In
Proposition~\ref{rescaling} we obtain a rescaled limit $G$ on a
coordinate tail in an ultrapower such that
$G(x+Jh)-G(x)=J(G(x+h)-G(x))$. The restriction $p>2$ enters in
\eqref{energy}. On returning to $Z_p$ we obtain two copies of the
same map on a smaller tail. The relative K\"unneth formula detects
the parity of the remaining finite dimension.

\section{Coordinates and a block estimate}

Fix $2<p<\infty$ and write $p'=p/(p-1)$. For $1<s<\infty$ and
$b\in\ell_s$, put
\[
  \Omega_s(b)_j=b_j\log\frac{|b_j|}{\|b\|_s}.
\]
A zero coordinate contributes zero, and $\Omega_s(0)=0$.
Write $\Omega=\Omega_p$. We use the model of $Z_p$ from
\cite[\S6]{KP} given by
\[
 X=\{(a,b)\in\R^\N\times\ell_p:a-\Omega(b)\in\ell_p\},\qquad
 N(a,b)=\|b\|_p+\|a-\Omega(b)\|_p.
\]
Let $\theta(t)=t\log|t|$ for $t\ne0$ and $\theta(0)=0$. We also
apply $\theta$ coordinatewise. Set
\[
 \Phi(a,b)=\|b\|_p^p+\|a-\theta(b)\|_p^p,\qquad
 \iota u=(u,0),\quad q(a,b)=b,\quad \sigma v=(\Omega(v),v).
\]
Thus $J=\iota q$. A block projection $P_A$, $A\subseteq\N$, keeps
the coordinates of both components in $A$ and sets the others to
zero. Write $P_m=P_{\{1,\ldots,m\}}$ and $Q_m=I-P_m$.

\begin{lemma}\label{coordinates}
There is a Banach norm $\|\cdot\|$ on $X$ equivalent to $N$ for
which $\iota$ is isometric, $q$ is contractive, and simultaneous
sign changes in the two components are isometries. The maps
\begin{equation}\label{chart}
 (u,v)\mapsto\iota u+\sigma v,\qquad
 (a,b)\mapsto(a-\Omega(b),b)
\end{equation}
are inverse homeomorphisms between $\ell_p\times\ell_p$ and $X$.
Both preserve boundedness and are uniformly continuous on bounded sets.

The function $\Phi$ is uniformly continuous on bounded sets and
additive on disjoint blocks. For each $2<r<p$,
\begin{equation}\label{growth}
 \begin{gathered}
 \inf_{\|z\|\ge d}\Phi(z)>0\quad(d>0),\qquad
 \lim_{\|z\|\to\infty}\frac{\Phi(z)}{\|z\|}=\infty,\\
 \Phi(tz)\le C_{p,r}|t|^r\qquad(\|z\|\le1,\ |t|\le1).
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
The scalar inequality
\[
 |\theta(s+t)-\theta(s)-\theta(t)|\le C\sqrt{|st|}
\]
follows by homogeneity from the case $s=1$, $|t|\le1$. Near zero
the left side is $O(|t|(1+|\log|t||))$. By H\"older's inequality,
\begin{equation}\label{defect}
 \|\theta(b+d)-\theta(b)-\theta(d)\|_p
 \le C\|b\|_p^{1/2}\|d\|_p^{1/2}.
\end{equation}
Since $\theta(b)=\Omega(b)+b\log\|b\|_p$, this also proves that $X$
is a vector space.

Put $\beta=1/(p-1)$. Define $\|(a,b)\|$ as the supremum of
$\big|\sum_j(a_jd_j-b_jc_j)\big|$ over all finitely supported $c,d$
satisfying
\[
 \|d\|_{p'}+\|c-\beta\Omega_{p'}(d)\|_{p'}\le1.
\]
For $x,y>0$, substitution of $x=ty^\beta$ gives
$xy|\log(x/y^\beta)|\le C_p(x^p+y^{p'})$. Applying this to normalized
coordinates gives
\[
 \left|\sum_j\big(\Omega(b)_j d_j-\beta b_j\Omega_{p'}(d)_j\big)\right|
 \le C_p\|b\|_p\|d\|_{p'}.
\]
It follows that $\|(a,b)\|\le C_p N(a,b)$. Taking $d=0$ gives
$\|b\|_p\le\|(a,b)\|$. Taking $c=\beta\Omega_{p'}(d)$ now gives
$\|a-\Omega(b)\|_p\le C_p\|(a,b)\|$. The isometry assertions follow
from the definition. In particular all block projections are contractive.

The map $b\mapsto b\log\|b\|_p$ is uniformly continuous on bounded
sets, as is seen by replacing $\|b\|_p$ in the logarithm by
$\max\{\varepsilon,\|b\|_p\}$ and letting $\varepsilon\downarrow0$.
By \eqref{defect},
\[
 \|\Omega(b+d)-\Omega(b)-\Omega(d)\|_p\longrightarrow0
 \quad\text{as }\|d\|_p\to0,
\]
uniformly for bounded $b$. Subtraction in \eqref{chart} proves the
two continuity assertions. Boundedness in either set of coordinates
is equivalent to boundedness in the other by the definition of $N$.
Thus a Cauchy sequence in $X$ has Cauchy coordinates in
$\ell_p\times\ell_p$, and their limits give its limit in $X$.
The same charts show that finitely supported pairs are dense.
Consequently $P_m z\to z$ for every $z\in X$.

Each of $N(z)$ and $\Phi(z)^{1/p}$ is bounded by
$C_p t(1+|\log t|)$ when the other equals $t>0$. In either case
$\|b\|_p\le t$ and the two residuals differ by $b\log\|b\|_p$.
This proves the first two assertions of \eqref{growth}. For the
last, use $N(tz)=|t|N(z)$ and the bound
$s^p(1+|\log s|)^p\le C_{p,r,M}s^r$ for $0<s\le M$.
Finally, the change in $a-\theta(b)$ under an increment $(c,d)$
has norm at most
$\|c-\theta(d)\|_p+C\sqrt{\|b\|_p\|d\|_p}$ by \eqref{defect}.
This proves uniform continuity of $\Phi$ on bounded sets.
Additivity on disjoint blocks follows from its definition.
\end{proof}

Let $\U$ be a free ultrafilter on a countably infinite set $I$.
We write $[z_i]$ for the class of a bounded family in the ultrapower
$X_\U$, with norm $\ulim\|z_i\|$. We use the same symbols for the
induced maps $J,q,\iota,\sigma$ and put $\Phi([z_i])=\ulim\Phi(z_i)$.
Lemma~\ref{coordinates} justifies these conventions. The estimates
in \eqref{growth} are uniform in $\U$. Vectors of norm at most one
have representatives in the unit ball by radial retraction, and
for $\|[z_i]\|\ge d>0$ we have $\|z_i\|\ge d/2$ for $\U$-almost
all $i$. An internal block is the range of $[P_{A_i}]$.
Disjoint blocks have disjoint
index sets for $\U$-almost all $i$. For disjointly supported
$z_1,\ldots,z_n$ in $X$ or $X_\U$, put $t_n=p^{-1}\log n$. Then
\begin{equation}\label{identity}
 \Phi\left(n^{-1/p}\sum_{j=1}^n(z_j-t_nJz_j)\right)
     =\frac1n\sum_{j=1}^n\Phi(z_j).
\end{equation}
This follows from $\theta(n^{-1/p}b)=n^{-1/p}(\theta(b)-t_nb)$.

The next lemma uses two different cardinalities of sets of blocks.
For a related argument on the canonical coordinate pairs of
finite-dimensional $Z_2$, see Gordon, Junge, Meyer and Reisner
\cite[Lemma~6 of the preprint]{GJMR}.

\begin{lemma}\label{blocks}
Given $B,L,\delta>0$, there is an integer $n_0$ with the following
property, independently of $\U$. Suppose $D_1,\ldots,D_l$ are
disjoint internal blocks, $v_j\in D_j$, $\|v_j\|\le B$, and
\[
 T:\Span\{v_j,Jv_j:1\le j\le l\}\longrightarrow X_\U
\]
is linear with $\|T\|\le L$ and $Tv_j,TJv_j\in D_j$.
If $\|TJv_j-JTv_j\|\ge\delta$ for every $j$, then $l\le n_0$.
\end{lemma}

\begin{proof}
Otherwise we may restrict to $k^2$ blocks for arbitrarily large $k$.
Put $w_j=Tv_j$ and $z_j=TJv_j-Jw_j$. If $|S|=n>1$, both
\[
 n^{-1/p}\sum_{j\in S}(v_j-t_nJv_j)
 \quad\text{and}\quad
 n^{-1/p}\sum_{j\in S}(w_j-t_nJw_j)
\]
are bounded in norm independently of $S$ and $k$, by
\eqref{identity} and \eqref{growth}. Applying $T$ to the first sum
and subtracting the second gives
\[
 \left\|n^{-1/p}\sum_{j\in S}z_j\right\|\le C/t_n .
\]
Hence $\Phi$ of this normalized sum is at most $\varepsilon_n$,
where $\varepsilon_n\to0$ independently of the system.

Write $z_j=(a_j,b_j)$ on representatives and put
$c_j=a_j-\theta(b_j)$. The families $b_j,c_j$ define elements of
$(\ell_p)_\U$. By disjointness and the scaling formula for $\theta$,
\[
 \frac1n\sum_{j\in S}
  \big(\|b_j\|_p^p+\|c_j+t_n b_j\|_p^p\big)\le\varepsilon_n.
\]
Partition the indices into $k$ sets of size $k$ and average their
inequalities. Use the inequality once more for all $k^2$ indices.
Since $t_{k^2}=2t_k$ and
$c_j=2(c_j+t_k b_j)-(c_j+t_{k^2}b_j)$, we get
\[
 \frac1{k^2}\sum_{j=1}^{k^2}\Phi(z_j)
 \le C_p(\varepsilon_k+\varepsilon_{k^2})\longrightarrow0 .
\]
This contradicts \eqref{growth} and $\|z_j\|\ge\delta$.
\end{proof}

\section{Rescaling on a coordinate tail}

Let $f:X\to X$ satisfy
\begin{equation}\label{coarse}
 \|f(x)-f(y)\|\le L\|x-y\|+L\qquad (x,y\in X)
\end{equation}
for some $L\ge1$. Choose a free ultrafilter $\U$ on a countably
infinite set $I$, points $c_i\in X$, numbers $R_i\ge1$ with
$\ulim R_i=\infty$, and integers $m_i\ge1$. For these data put
\begin{equation}\label{scales}
 \begin{aligned}
 f_i(x)&=R_i^{-1}\big(f(c_i+R_ix)-f(c_i)\big),&
 F([x_i])&=[f_i(x_i)],\\
 Q&=[Q_{m_i}],& \E&=QX_\U,\qquad G=QF|_{\E}.
 \end{aligned}
\end{equation}
By \eqref{coarse}, $F:X_\U\to X_\U$ is $L$-Lipschitz and $F(0)=0$.

\begin{proposition}\label{rescaling}
There is a choice of data in \eqref{scales} for which
\begin{equation}\label{strong}
 G(x+Jh)-G(x)=G(Jh)=JG(h)=J\big(G(x+h)-G(x)\big)
 \qquad(x,h\in\E).
\end{equation}
\end{proposition}

We first give the estimate used to pass from a plane to its translates.

\begin{lemma}\label{divergence}
Let $r>2$ and let $e:\R^2\times\R\to\R^2$ be Lipschitz with
$e(s,0)=0$. Suppose that for each $a\in\R^2$, $|a|\le1$, we have
\[
 \Div_s e+a\cdot\partial_\tau e\le C|a|^r
 \quad\text{almost everywhere in }\R^2\times\R .
\]
Then $e=0$.
\end{lemma}

\begin{proof}
Taking first a countable dense set of $a$'s, we obtain the
inequality for every $a$ on a common set of full measure. Put
$r'=r/(r-1)$ and $z=\partial_\tau e$. Since $z$ is essentially
bounded, we may take $a=\kappa |z|^{r'-2}z$ for $z\ne0$ and $a=0$
otherwise, with $\kappa>0$ small enough that $|a|\le1$ and
$c=\kappa-C\kappa^r>0$. Thus
\[
 \Div_s e+c|\partial_\tau e|^{r'}\le0 .
\]

Fix $T>0$, set $I_T=[-T,T]$ and let $\zeta_R(s)=\zeta(s/R)$,
where $0\le\zeta\in C_c^\infty(\R^2)$ is one on the unit disk.
Write
\[
 A_R=\int_{I_T}\int_{\R^2}\zeta_R^r|\partial_\tau e|^{r'}\,ds\,d\tau.
\]
As $e(s,0)=0$, we have
$\|e(s,\cdot)\|_{L^{r'}(I_T)}
 \le2T\|\partial_\tau e(s,\cdot)\|_{L^{r'}(I_T)}$.
Integration by parts in $s$ and H\"older's inequality give
\[
 \begin{aligned}
 cA_R
 &\le r\int_{I_T}\int_{\R^2}\zeta_R^{r-1}|e|\,|\nabla\zeta_R|\,ds\,d\tau\\
 &\le 2Tr A_R^{1/r'}
     \left(2T\int_{\R^2}|\nabla\zeta_R|^r\,ds\right)^{1/r}.
 \end{aligned}
\]
Consequently
\begin{equation}\label{energy}
 A_R\le C_T R^{2-r}\int_{\R^2}|\nabla\zeta|^r\,ds\longrightarrow0.
\end{equation}
It follows that $\partial_\tau e=0$ almost everywhere on every
strip $\R^2\times I_T$. Absolute continuity on lines and continuity
of $e$ give the conclusion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{rescaling}]
We maximize an averaged trace on two-dimensional planes. For other
uses of extremal derivatives on finite-dimensional subspaces, see
Lindenstrauss, Preiss and Ti\v{s}er \cite[Chapters~9 and~13]{LPT}.

\smallskip
\noindent\emph{The trace.}
Call $\varphi=[\varphi_i]$ admissible if $\varphi_i\in X^*$ has norm
at most one and finite support in $(m_i,\infty)$. We write
$\varphi([z_i])=\ulim\varphi_i(z_i)$. These functionals norm $\E$.
Indeed, for $z=[z_i]\in\E$ we may replace $z_i$ by $Q_{m_i}z_i$
and then truncate it to a finite interval with error at most $1/R_i$.
Compose a norming functional for the truncation with the projection
onto this interval. In particular every vector in $\E$ has
representatives of finite support in the prescribed tails.

Fix $0\le\eta\in C_c^\infty(\R^2)$ of integral one and put
$\eta_d(s)=d^{-2}\eta(s/d)$ for $d>0$. For $x,u,v\in\E$ and
$\varphi$ admissible let
\[
 \begin{aligned}
 g_\varphi(z)&=(\varphi F(z),-\varphi JF(z)),\qquad Ps=s_1u+s_2v,\\
 \test(x,u,v,\varphi,d)
 &=-\int_{\R^2}g_\varphi(x+Ps)\cdot\nabla\eta_d(s)\,ds .
 \end{aligned}
\]
By Rademacher's theorem and integration by parts, $\test$ is the
$\eta_d$-average of the trace of the derivative of
$s\mapsto g_\varphi(x+Ps)$. In particular
\begin{equation}\label{tracebound}
 |\test|\le L(\|u\|+\|v\|).
\end{equation}
There is no independence assumption on $u,v$.

For each choice of data take the supremum of
$\test(x,Jv,v,\varphi,d)$ over $x,v\in\E$, $\|v\|\le1$,
$\varphi$ admissible and $d>0$. Let $\alpha$ be the infimum of
these suprema over all data. We shall prove that $\alpha=0$.

Suppose $\alpha>0$. Allow arbitrary $u,v\in\E$ and put
\begin{equation}\label{penalty}
 K(u,v)=\gamma\big(\Phi(u)+\Phi(v)\big)+M\Phi(u-Jv).
\end{equation}
Choose $\gamma>0$ so small that $K(Jv,v)\le\alpha/4$ whenever
$\|v\|\le1$. By \eqref{growth} and \eqref{tracebound},
$\test-K\ge0$ implies $\|u\|,\|v\|\le B$ for a constant $B$
independent of $M\ge0$ and the data. Fix $M$ so large that
\begin{equation}\label{close}
 \test-K\ge0\quad\Longrightarrow\quad\|u-Jv\|\le\alpha/(4L).
\end{equation}
Indeed, under this hypothesis $M\Phi(u-Jv)\le2LB$.
For given data let $\Lambda=\sup(\test-K)$, where the supremum
runs over all tests. Its infimum $\lambda$ over the data satisfies
$3\alpha/4\le\lambda<\infty$.

\smallskip
\noindent\emph{Attainment of the infima.}
For a sequence of choices of data on index sets $I_j$ with
ultrafilters $\U_j$, take a free ultrafilter $\V$ on $\N$.
On the disjoint union of the $I_j$ use the ultrafilter for which
\[
  \lim_{\U}=\lim_{j\to\V}\lim_{i\to\U_j}.
\]
Thus a set belongs to $\U$ if its intersection with $I_j$ belongs
to $\U_j$ for $\V$-almost all $j$. Retain the data on each row.
In particular $\ulim R_i=\infty$.

Each test for the resulting data restricts, on representatives,
to a test in each row with the same $d$. Take representatives
in the indicated tails, uniformly bounded over all indices.
For the constraint $\|v\|\le1$ we may retract the representatives
radially to the unit ball without changing the class. The test
value is the $\V$-limit of the row values. Indeed the maps on the
test planes in the row ultrapowers are uniformly Lipschitz and
uniformly bounded on the support of $\eta_d$, so finite sums
approximate the integrals uniformly. The same limit rule for $K$
follows from its definition. The supremum for the combined data
is therefore at most the $\V$-limit of the row suprema. Applying
this to minimizing sequences proves attainment of both infima.

\smallskip
\noindent\emph{Changes of data.}
Start with $\Lambda=\lambda$ and denote the corresponding tail by
$\E_0$. Increasing $m_i$ restricts the tests, so the supremum
on the smaller tail $\E$ is still $\lambda$. For $b=[b_i]\in\E$
and $\rho>0$ we may also replace $F$ by
\begin{equation}\label{zoom}
 \widetilde F(z)=\rho^{-1}\big(F(b+\rho z)-F(b)\big).
\end{equation}
Use centers $c_i+R_ib_i$ and radii $\max\{1,\rho R_i\}$.
The new radii equal $\rho R_i$ for $\U$-almost all $i$.
Each new test is an old test with center
$b+\rho x$, radius $\rho d$ and unchanged $u,v,\varphi$.
This preserves the minimum on both $\E$ and $\E_0$. Combining
rows as above also preserves both minima, by retaining both
sequences of cutoffs. We continue to write $\E_0$ for the
original tail carried through these operations and $\E$ for the
current smaller tail.

\smallskip
\noindent\emph{An extremal plane.}
For each sufficiently large $j$ choose a test in $\E$ with
$\test-K\ge\lambda-1/j$. Since the trace is averaged against a
probability density, there is a point $s_j$ of differentiability
of $s\mapsto g_{\varphi_j}(x_j+P_js)$ at which the derivative
$A_j$ satisfies
\[
  \tr A_j\ge\lambda+K(u_j,v_j)-2/j.
\]
Use \eqref{zoom} at $b_j=x_j+P_js_j$ with $\rho_j>0$ so small
that the resulting map $\widetilde g_{\varphi_j}$ satisfies
\[
 \sup_{|s|\le j}|\widetilde g_{\varphi_j}(P_js)-A_js|\le1/j .
\]
Here $\rho_j$ is fixed within row $j$. Thus the radii of the new
data still tend to infinity in each row. Neither a uniform bound
on $b_j$ nor a positive lower bound on $\rho_j$ is needed. The
new maps on the row ultrapowers vanish at zero and are all
$L$-Lipschitz.

Combine these rows. The directions are bounded by $B$, so their
representatives may be chosen uniformly bounded by $B+1$.
Let $u,v,\varphi$ be given by the combined representatives and
$A=\lim_{j\to\V}A_j$, which exists by the Lipschitz bound.
For the resulting map we have
\begin{equation}\label{plane}
 g_\varphi(Ps)=As\quad(s\in\R^2),\qquad \tr A-K(u,v)=\lambda.
\end{equation}
The inequality $\ge\lambda$ follows by taking limits, and the
reverse inequality follows by testing on this plane. Choose an
internal block $D$ in $\E$ supporting $u,v,\varphi$, represented
by finite intervals after the current cutoffs. The lengths of
these intervals may be unbounded. Write $P_D$ for its projection.

\smallskip
\noindent\emph{Translations off the block.}
We claim that
\begin{equation}\label{stable}
 g_\varphi(Ps+w)=As\qquad(s\in\R^2,\ w\in\E_0,\ P_Dw=0).
\end{equation}
Fix such a $w$ with $\|w\|\le1$ and set
\[
 e(s,\tau)=g_\varphi(Ps+\tau w)-As .
\]
This is a Lipschitz map with $e(s,0)=0$. Fix $2<r<p$.
For $a=(a_1,a_2)$, $|a|\le1$, we have
\[
 \begin{aligned}
 &K(u+a_1w,v+a_2w)-K(u,v)\\
 &\qquad=\gamma\big(\Phi(a_1w)+\Phi(a_2w)\big)
         +M\Phi(a_1w-a_2Jw)\le C|a|^r .
 \end{aligned}
\]
Indeed $w,Jw$ are supported off $D$, so the equality follows by
additivity. For the estimate use \eqref{growth}, which holds
on any fixed ball with a change of constant.

Fix $b\in\R$. On the plane $\tau=b+a\cdot s$ the directions are
$u+a_1w,v+a_2w$. At $s_0$ take the test with center
$Ps_0+(b+a\cdot s_0)w$. The upper bound $\lambda$ on $\E_0$
and \eqref{plane} show that every $\eta_d$-average about $s_0$
of the divergence of $s\mapsto e(s,b+a\cdot s)$ is at most
$C|a|^r$. Letting $d\downarrow0$ gives this bound almost everywhere
on the plane. Fubini's theorem in $(s,b)$ and the chain rule at
points of differentiability of $e$ give
\[
 \Div_s e+a\cdot\partial_\tau e\le C|a|^r
 \quad\text{almost everywhere in }\R^2\times\R .
\]
Lemma~\ref{divergence} gives $e=0$. Varying $\tau$ proves
\eqref{stable} for arbitrary $w$ as claimed.

\smallskip
\noindent\emph{Iteration.}
Move the current cutoffs to the right endpoints of the intervals
representing $D$ and repeat the construction. At each subsequent
use of \eqref{zoom}, the center $b$ is supported off every
earlier block. Thus for an earlier plane and $P_Dw=0$, $w\in\E_0$,
\[
 \rho^{-1}\big(g_\varphi(b+\rho(Ps+w))-g_\varphi(b)\big)=As .
\]
The same identity survives the combination of rows. Indeed, for
a vector in the combined $\E_0$ off the combined block, project
its representatives onto the original tail and off the block in
each row. This leaves its class unchanged and permits application
of the identity in every row. For each new plane \eqref{stable}
holds on the whole of $\E_0$ since we have retained the upper
bound there. In particular it allows translations in earlier blocks.

For any finite $l$ we therefore obtain, for a single choice of data,
disjoint blocks $D_j$ with $u_j,v_j,\varphi_j,A_j$ as in
\eqref{plane} and \eqref{stable}, $1\le j\le l$. All these
directions belong to $\E_0$ and all the functionals are admissible
for $\E_0$. Applying \eqref{stable} to each block gives
\begin{equation}\label{simultaneous}
 g_{\varphi_j}\left(\sum_{\nu=1}^l
        (s_{\nu,1}u_\nu+s_{\nu,2}v_\nu)\right)=A_js_j
 \qquad(s_\nu\in\R^2).
\end{equation}

\smallskip
\noindent\emph{A common linear operator.}
Let $U=\Span\{u_j,v_j:1\le j\le l\}$ and
$V=U+\Span\{Jv_j:1\le j\le l\}$. There is a linear operator
$T:V\to X_\U$ of norm at most $L$ such that
\begin{equation}\label{operator}
 \varphi_j(Tu_j-JTv_j)\ge\tr A_j-\alpha/8
 \qquad(1\le j\le l).
\end{equation}
To see this, write $V=U\oplus U'$ and convolve $F|_V$ with a
product of smooth compactly supported probability densities.
Use a fixed density on $U$ and one supported in the ball of
radius $\varepsilon$ on $U'$, omitting any zero-dimensional
factor. Take the derivative of this convolution at zero.
It has norm at most $L$ since convolution preserves the Lipschitz
bound. In directions $u\in U$ these derivatives converge as
$\varepsilon\downarrow0$ to those obtained by convolving $F|_U$
on $U$ alone. The error is at most $L\varepsilon$ times the
$L^1$-norm of the derivative of the fixed density in direction $u$.
By \eqref{simultaneous}, $g_{\varphi_j}|_U$ is linear, and the
derivatives of its two components along $u_j$ and $v_j$,
respectively, sum to $\tr A_j$. Thus a single sufficiently small
$\varepsilon$ gives \eqref{operator} for all $j$.

Replace $T$ by $\sum_j P_{D_j}T P_{D_j}|_V$. Its norm does not
increase. Indeed, $V$ is invariant under block sign changes.
Average the conjugates of $T$ by independent signs on the blocks,
using the same sign on source and target for each block, and
project onto their union. Since $\varphi_j$ is supported on $D_j$
and $J$ commutes with the projections, \eqref{operator} is unchanged.
By \eqref{plane} and \eqref{close},
\[
 \begin{aligned}
 \|TJv_j-JTv_j\|
 &\ge\tr A_j-\alpha/8-L\|u_j-Jv_j\|\\
 &\ge3\alpha/4-\alpha/8-\alpha/4>\alpha/4 .
 \end{aligned}
\]
Restricting $T$ to the span of the $v_j,Jv_j$ contradicts
Lemma~\ref{blocks} for sufficiently large $l$. Thus $\alpha=0$.

\smallskip
\noindent\emph{The increment identity.}
Take data attaining the infimum $\alpha=0$. Both signs of each
admissible functional are allowed, so every test with $u=Jv$ and
$\|v\|\le1$ vanishes. Given $x,h\in\E$, put
$B(s,t)=G(x+sJh+th)$. In the sense of distributions on $\R^2$,
\begin{equation}\label{weak}
 \partial_s B=J\partial_t B .
\end{equation}
Indeed, for $\|h\|\le1$ the tests give zero for every translate
and scale of the mollified divergence of
$(\varphi B,-\varphi JB)$, since $\varphi Q=\varphi$ and $JQ=QJ$.
Letting the scale tend to zero proves the scalar identities.
The functionals separate points of $\E$, hence also the vectors
obtained by integration against test functions. Rescaling both
variables removes the restriction on $\|h\|$.

As $J^2=0$, \eqref{weak} implies $\partial_s^2 B=0$.
Mollifying and passing to the limit shows that $B(s,t)$ is
affine in $s$ for every $t$. For fixed $h$ the slope is independent
of the base point, since
\[
 \|G(x+sJh)-G(x'+sJh)\|\le L\|x-x'\|
 \qquad(s\in\R).
\]
Taking $x=0$ gives the common slope $G(Jh)$. By \eqref{weak},
$\partial_t(JB)=G(Jh)$ as well. Integration, first at an arbitrary
base point and then at zero, gives \eqref{strong}.
\end{proof}

\section{Returning to the original spaces}

It suffices to consider the hyperplane
\[
  H=\{(a,b)\in X:b_1=0\}.
\]
Indeed, two closed subspaces of the same finite codimension are
isomorphic. Their intersection has finite-dimensional complements
of equal dimension in the two subspaces.

Suppose that $f:X\to H$ is a uniform homeomorphism. Subdivision of
line segments gives \eqref{coarse} for $f$ and $f^{-1}$ with a
common $L$. Regard $f$ as a map into $X$ and choose data as in
Proposition~\ref{rescaling}. The maps $f_i:X\to H$ are
homeomorphisms fixing zero, and
\begin{equation}\label{both}
 \begin{aligned}
 \|f_i(x)-f_i(x')\|&\le L\|x-x'\|+L/R_i,\\
 \|f_i^{-1}(y)-f_i^{-1}(y')\|&\le L\|y-y'\|+L/R_i.
 \end{aligned}
\end{equation}

\subsection*{Two copies of the same map}
Write $Y_i=\ell_p(\{m_i+1,m_i+2,\ldots\})$ and let $Y$ be their
Banach space ultraproduct over $\U$. The charts \eqref{chart}
identify $\E$ with $Y\times Y$. For $v\in Y$ put
\[
 g(v)=qG(\sigma v),\qquad \iota a(v)=G(\sigma v)-\sigma g(v).
\]
Since $J\sigma v=\iota v$, \eqref{strong} gives
\[
 G(x+\iota v)-G(x)=G(\iota v)=\iota g(v).
\]
It follows that $g$ is additive and bounded on the unit ball,
hence linear. In particular
\begin{equation}\label{triangular}
 G(\iota u+\sigma v)=\iota\big(g(u)+a(v)\big)+\sigma g(v).
\end{equation}

Write $x_i\simeq y_i$ if $\ulim\|x_i-y_i\|=0$. On finite products
use the maximum norm. Define continuous $g_i,a_i:Y_i\to Y_i$ by
\[
 Q_{m_i}f_i(\sigma v)=\iota a_i(v)+\sigma g_i(v).
\]
These maps represent $g,a$, respectively. By \eqref{both} and
Lemma~\ref{coordinates}, they preserve boundedness and the relation
$\simeq$ on bounded families. Thus for \emph{all} bounded families
$u_i,v_i\in Y_i$, \eqref{triangular} gives
\begin{equation}\label{approx}
 Q_{m_i}f_i(\iota u_i+\sigma v_i)
 \simeq\iota\big(g_i(u_i)+a_i(v_i)\big)+\sigma g_i(v_i).
\end{equation}
We also have $g_i(u_i-v_i)\simeq g_i(u_i)-g_i(v_i)$.

\subsection*{A smaller tail}
Put $D_i=P_{m_i}H$, so that $\dim D_i=2m_i-1$.
Choose $k_i>m_i$ so large that
\begin{equation}\label{compact}
 \sup_{\substack{y\in D_i\\ \|y\|\le R_i}}
       \|Q_{k_i} f_i^{-1}(y)\|\le1/R_i.
\end{equation}
Indeed, for each fixed $i$ the preimage of this ball is compact,
and $Q_k$ converges uniformly to zero on compact sets.
Put $V_i=\ell_p(\{k_i+1,k_i+2,\ldots\})\subset Y_i$.

\begin{lemma}\label{separation}
For any bounded $u_i,v_i\in V_i$ we have
\begin{equation}\label{separated}
 \ulim\|u_i-v_i\|_p\le L\,\ulim\|g_i(u_i)-g_i(v_i)\|_p .
\end{equation}
Let $B_i$ be the closed unit ball of $V_i$. There exist continuous
maps $\ell_i:Y_i\to B_i$ such that
\begin{equation}\label{inverse}
 v_i\in B_i,\quad s_i\simeq g_i(v_i)
 \quad\Longrightarrow\quad \ell_i(s_i)\simeq v_i .
\end{equation}
\end{lemma}

\begin{proof}
Set $w_i=u_i-v_i$ and $y_i=P_{m_i}f_i(\iota w_i)$. Then
$y_i\in D_i$ is bounded, so $\|y_i\|\le R_i$ for $\U$-almost
all $i$. For these indices \eqref{both} and \eqref{compact} give
\[
 \begin{aligned}
 \|w_i\|_p
 &=\|Q_{k_i}\iota w_i\|\\
 &\le\|Q_{k_i}(\iota w_i-f_i^{-1}(y_i))\|
        +\|Q_{k_i}f_i^{-1}(y_i)\|\\
 &\le L\|Q_{m_i} f_i(\iota w_i)\|+(L+1)/R_i.
 \end{aligned}
\]
Apply \eqref{approx} with second coordinate zero and use the
isometry of $\iota$ and the additivity of $g$ to get \eqref{separated}.

Write $S_i=g_i(B_i)$. For each $s\in Y_i$ choose $v_s\in B_i$ with
\[
 \|s-g_i(v_s)\|_p<\dist(s,S_i)+1/R_i.
\]
There is an open neighborhood of $s$ on which the same choice
works with $2/R_i$ in place of $1/R_i$. Take a locally finite
continuous partition of unity subordinate to this cover of the
metric space $Y_i$. The corresponding convex combinations of the
$v_s$ define $\ell_i$.

If $s_i\simeq g_i(v_i)$ with $v_i\in B_i$, every $v_s$ occurring
with positive weight at $s_i$ satisfies
\[
 \|g_i(v_s)-g_i(v_i)\|_p\le2\|s_i-g_i(v_i)\|_p+2/R_i.
\]
For each $i$ take such a $v_s$ maximizing $\|v_s-v_i\|_p$.
By \eqref{separated} this maximum tends to zero along $\U$.
The same is true of the distance of the convex combination to
$v_i$, proving \eqref{inverse}.
\end{proof}

\subsection*{A change of coordinates}
Let
\[
 \mathcal X_i=P_{k_i}X\times V_i\times V_i,\qquad
 \mathcal Y_i=D_i\times Y_i\times Y_i .
\]
The two charts $\chi_i:\mathcal X_i\to X$ and
$\psi_i:\mathcal Y_i\to H$ are both given by
$(d,u,v)\mapsto d+\iota u+\sigma v$. In each case we apply
\eqref{chart} only to the tail. By contractivity of the projections,
the estimates on bounded sets for these charts and their inverses
are independent of $i$. The maps
\[
 b_i(u,v)=P_{m_i}f_i(\iota u+\sigma v)\qquad(u,v\in V_i)
\]
also preserve boundedness and $\simeq$ on bounded families.
Define a homeomorphism of $\mathcal Y_i$ by
\[
 \begin{aligned}
 C_i(d,r,s)&=\big(d-b_i(\ell_i(r'),\ell_i(s)),\,r',\,s\big),
     \qquad r'=r-a_i(\ell_i(s)),\\
 C_i^{-1}(d',r',s)&=\big(d'+b_i(\ell_i(r'),\ell_i(s)),\,
                              r'+a_i(\ell_i(s)),\,s\big).
 \end{aligned}
\]
Set
\[
 T_i=C_i\circ\psi_i^{-1}\circ f_i\circ\chi_i,\qquad
 W_i=\{0\}\times V_i\times V_i,\qquad
 A_i=\{0\}\times S_i\times S_i ,
\]
where $S_i=g_i(B_i)$.

\begin{lemma}\label{control}
For bounded families $x_i\in\mathcal X_i$, $y_i\in\mathcal Y_i$,
\begin{align}
 x_i\simeq0&\ \Longrightarrow\ T_ix_i\simeq0,\qquad
 y_i\simeq0\ \Longrightarrow\ T_i^{-1}y_i\simeq0,\label{ctr0}\\
 \|x_i\|\le1,\quad \ulim\dist(x_i,W_i)=0
  &\ \Longrightarrow\ \ulim\dist(T_ix_i,A_i)=0,\label{ctr1}\\
 \ulim\dist(y_i,A_i)=0
  &\ \Longrightarrow\ \ulim\dist(T_i^{-1}y_i,W_i)=0.\label{ctr2}
\end{align}
\end{lemma}

\begin{proof}
For $u_i,v_i\in B_i$ we show that
\begin{equation}\label{matching}
 x_i\simeq(0,u_i,v_i)
 \quad\Longleftrightarrow\quad
 T_ix_i\simeq(0,g_i(u_i),g_i(v_i)).
\end{equation}
If the left side holds, then by \eqref{approx}
\[
 \psi_i^{-1}f_i\chi_i(x_i)
 \simeq\big(b_i(u_i,v_i),\,g_i(u_i)+a_i(v_i),\,g_i(v_i)\big).
\]
For the last coordinate $s_i$, \eqref{inverse} gives
$\ell_i(s_i)\simeq v_i$. Thus the corrected second coordinate
satisfies $r_i'\simeq g_i(u_i)$ and $\ell_i(r_i')\simeq u_i$.
The first coordinate after correction is therefore equivalent
to zero.

Conversely, if $y_i\simeq(0,g_i(u_i),g_i(v_i))$, applying
\eqref{inverse} twice in the formula for $C_i^{-1}$ gives
\[
 C_i^{-1}y_i\simeq
 \big(b_i(u_i,v_i),\,g_i(u_i)+a_i(v_i),\,g_i(v_i)\big)
 \simeq\psi_i^{-1}f_i\chi_i(0,u_i,v_i).
\]
By \eqref{both} and the chart estimates,
$T_i^{-1}y_i\simeq(0,u_i,v_i)$. This proves \eqref{matching}.

Taking $u_i=v_i=0$ gives \eqref{ctr0}. For \eqref{ctr1} take
the last two coordinates of $x_i$. For \eqref{ctr2} choose
points of $A_i$ within $\dist(y_i,A_i)+1/R_i$ of $y_i$.
These estimates require no common modulus of continuity for the
maps $\ell_i$.
\end{proof}

\section{Parity of the codimension}

For a normed space $Z$, a nonempty subset $A$ and $0<\delta<r$,
write
\[
 \pair(Z,A;r,\delta)=
 \big(\Ball_Z(r),\{z\in\Ball_Z(r):\dist(z,A)>\delta\}\big),
\]
where $\Ball_Z(r)$ is the open ball of radius $r$ about zero.
Increasing $r$ and decreasing $\delta$ gives inclusions of pairs.

\begin{lemma}\label{sandwich}
There are numbers
\[
 0<r_0<r_1<r_2<r_3<r_4<1,\qquad
 0<\delta_4<\delta_3<\delta_2<\delta_1<\delta_0<r_0
\]
such that for $\U$-almost all $i$, writing
\[
 \mathcal A_j=\pair(\mathcal X_i,W_i;r_j,\delta_j),\qquad
 \mathcal B_j=\pair(\mathcal Y_i,A_i;r_j,\delta_j),
\]
we have continuous maps of pairs
\begin{equation}\label{chain}
 \mathcal A_0\xrightarrow{T_i}\mathcal B_1
 \xrightarrow{T_i^{-1}}\mathcal A_2
 \xrightarrow{T_i}\mathcal B_3
 \xrightarrow{T_i^{-1}}\mathcal A_4 .
\end{equation}
The composite of any two consecutive arrows is the inclusion.
\end{lemma}

\begin{proof}
For each $\varepsilon>0$ there is $\rho>0$ such that for
$\U$-almost all $i$ the map $T_i$ sends the ball of radius $\rho$
into the ball of radius $\varepsilon$. Otherwise for every $n\ge1$
the set of indices admitting a counterexample of norm less than
$1/n$ belongs to $\U$. These sets decrease with $n$. At each
index take the largest such $n\le\lfloor R_i\rfloor$ and a
corresponding counterexample, using zero if there is none.
The chosen $n$ tends to infinity along $\U$, contrary to
\eqref{ctr0}. The same argument applies to $T_i^{-1}$.
Starting at $r_4=1/2$, choose the radii backwards so that all
four ball inclusions hold on a common set in $\U$.

Now set $\delta_0=r_0/2$ and choose the remaining thresholds
in increasing order of their indices. For an arrow $T_i$ we need
$0<\delta_{j+1}<\delta_j$ such that on the source ball
\[
 \dist(x,W_i)>\delta_j\quad\Longrightarrow\quad
 \dist(T_ix,A_i)>\delta_{j+1}
\]
for $\U$-almost all $i$. If no such choice exists, the preceding
selection argument applied to image distances at most $1/n$
gives points $x_i$ with $\dist(x_i,W_i)>\delta_j$ on a set
in $\U$ and $\ulim\dist(T_ix_i,A_i)=0$. Both points and images
lie in the chosen balls on that set. Taking the image family to
be zero elsewhere contradicts \eqref{ctr2}. For an arrow $T_i^{-1}$
interchange $W_i,A_i$ and use \eqref{ctr1}, since the image ball
has radius less than one. Intersect the finitely many sets in $\U$
so obtained. The last assertion follows from the inverse formulas.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Fix one index $i$ for which Lemma~\ref{sandwich} holds. Use
singular homology with coefficients in $\field$. If $D$ has finite
dimension $d\ge1$, the relative homology of $\pair(D,\{0\};r,\delta)$
is one-dimensional in degree $d$ and zero otherwise. The inclusions
for increasing radii and decreasing thresholds induce isomorphisms.
Indeed the two annuli retract radially onto a common sphere,
and the assertion follows from the long exact sequence of a pair.

In $\mathcal A_j$ contract the last two factors to zero by
multiplication by $1-t$, $0\le t\le1$. This preserves the distance
to $W_i$. Hence $H_*(\mathcal A_j)$ is concentrated in degree
$d=2k_i$ and the inclusion $\mathcal A_0\hookrightarrow\mathcal A_4$
induces an isomorphism in that degree. It follows from \eqref{chain}
that
\begin{equation}\label{middle}
 H_n(\mathcal B_1)\longrightarrow H_n(\mathcal B_3)
 \quad\text{is nonzero exactly when } n=d .
\end{equation}
Indeed, in degree $d$ the full composite factors through this map,
and in all other degrees the map factors through $H_n(\mathcal A_2)=0$.

For pairs we use the product
$(B,U)\times(C,V)=(B\times C,(U\times C)\cup(B\times V))$.
Since the norm is the maximum norm and $A_i=\{0\}\times S_i\times S_i$,
we have for $j=1,3$ the equality of pairs
\[
 \mathcal B_j=\pair(D_i,\{0\};r_j,\delta_j)
                    \times\mathcal C_j\times\mathcal C_j,\qquad
 \mathcal C_j=\pair(Y_i,S_i;r_j,\delta_j).
\]

We recall why the natural relative K\"unneth formula applies here
without any finiteness assumption. The second members $U,V$ are
open in $B,C$, respectively. By the small chains theorem, the
chains on $(U\times C)\cup(B\times V)$ may be replaced by the sum
of the chains on the two open sets. The Eilenberg--Zilber map
induces a quasi-isomorphism on this sum by the exact sequence for
the intersection and the sum, applied also on the tensor product
side. Passing to quotients gives a quasi-isomorphism from the
tensor product of the relative chain complexes to the relative
chains of the product pair. The algebraic K\"unneth formula over
a field now applies. See \cite[\S\S31, 33, 58, 59]{Mun} for the
chain results.

Let $e=\dim D_i=2m_i-1$ and denote by
$U_t:H_t(\mathcal C_1)\to H_t(\mathcal C_3)$ the inclusion map
on homology. The first factor induces an isomorphism between
one-dimensional spaces in degree $e$. Thus by naturality the
map in \eqref{middle} identifies with
\[
                 \bigoplus_{s+t=n-e} U_s\otimes U_t .
\]
Since it is nonzero for $n=d$, some $U_s$ is nonzero.
Over a field $U_s\otimes U_s$ is then nonzero as well.
Hence the map in \eqref{middle} is nonzero in the odd degree
$e+2s$, whereas $d=2k_i$ is even. This contradiction proves
the theorem.
\end{proof}

\begin{corollary}\label{parity}
Let $2<p<\infty$ and let $E,F$ be closed subspaces of finite
codimension in $Z_p$. Then $E$ and $F$ are uniformly homeomorphic
if and only if $\codim E\equiv\codim F\pmod 2$.
\end{corollary}

\begin{proof}
Shifting both sequences to the right by $k$ coordinates preserves
$N$. The images of $X$ and $H$ have codimensions $2k$ and $2k+1$
in $X$, respectively. Since closed subspaces of the same finite
codimension are isomorphic, the result follows from
Theorem~\ref{main}.
\end{proof}

\begin{corollary}\label{linear}
For $1<p<\infty$, $Z_p$ is not linearly isomorphic to any of
its closed hyperplanes.
\end{corollary}

\begin{proof}
For $p=2$ this is due to Das, Ferenczi and Rosendal \cite{DFR}.
For $p>2$ it follows from Theorem~\ref{main}. If $1<p<2$, an
isomorphism onto a hyperplane would give $Z_p\simeq_{\rm lin}
Z_p\oplus\R$. Taking duals and using the isomorphism of $Z_p^*$
with $Z_{p'}$ from \cite[Theorem~6.1]{KP} would give an
isomorphism of $Z_{p'}$ onto a hyperplane, contrary to
Theorem~\ref{main} since $p'>2$.
\end{proof}

The uniform hyperplane question for $Z_p$ with $1<p\le2$ is
not settled by this argument.

\section*{Acknowledgments}
The original draft was generated exclusively by GPT-Astra 6.3.
The manuscript has so far undergone almost no human revision, and
the arguments have not been subjected to systematic independent
verification.ny remaining errors.

\end{document}